\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sharp mode comparisons for fourth-order Steklov eigenvalues on warped balls},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title{Sharp mode comparisons for fourth-order Steklov eigenvalues on warped balls}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\subjclass[2020]{58J50, 35P15, 53C21}
\keywords{Steklov eigenvalues, warped products, optimal control, spectral ratios}
\begin{document}
\begin{abstract}
On three-dimensional warped balls with nonnegative Ricci curvature and strictly convex boundary, each normalized positive fourth-order Steklov mode can take values strictly below, equal to, or strictly above its Euclidean value on nonflat smooth metrics. We give both sharp endpoints and the joint range with the ordinary Steklov mode at fixed boundary slope. In all dimensions we bound ratios of different modes and determine the sharp lower ratio at prescribed slope. At sufficiently high degree the maximizing profile for the adjacent ratio in the relaxed class has exactly one drop; its distance from the boundary has an explicit first-order asymptotic.
\end{abstract}
\maketitle
\section{Introduction}
Steklov eigenvalues quantify boundary response to differential equations in the interior. Fourth-order variants, in which the interior equation is biharmonic, provide a different spectral scale from that of the harmonic Dirichlet-to-Neumann operator. Kuttler and Sigillito's fourth-order problems and the corresponding warped-product comparison theorems are discussed by Xiong \cite{Xiong}; in particular, lower Ricci curvature and boundary convexity constrain the spectra of the radial problems. Related work of Xiong, Yang and Yu \cite{XYU} examines shape optimization and explicit spectra on other geometries. Warped balls supply a setting in which individual angular modes can be followed exactly, enabling one to ask not just for a bound on the first eigenvalue but for sharp ranges, equality structures and comparisons between degrees.

Let $n\ge2$, and consider the warped-product metric $g=dr^2+h(r)^2g_{\mathbb S^{n-1}}$, $0\le r\le R$, with a smooth pole: $h'(0)=1$, all even derivatives including the value vanish at $0$, and $h>0$ off the pole. Assume $\operatorname{Ric}\ge0$ and strictly convex boundary. Use the outward normal and $\Delta=\operatorname{div}\nabla$. We study
\[
 \Delta^2 w=0,\qquad \partial_\nu w=0,\qquad
 \partial_\nu\Delta w+\xi w=0.
\]
Let $\xi_{(m)}$ be the $m$th distinct positive eigenvalue. Set
\[
 k=n-2,\quad p_m=m(m+k),\quad H=h(R),\quad c=h'(R),\quad
 F_m=H^3\xi_{(m)},\qquad E_m=m^2(2m+n).
\]
This paper addresses Question~35(2)--(3) of Lv, Xiong and Zou \cite{lxz}. Their Lemma~29 derives the radial quotient, and their Theorem~18 gives the three-dimensional lower bound $F_m\ge cE_m$. A central question is whether the Euclidean value itself determines the extremal geometry. At fixed boundary radius and slope, the radial geometry can vary across the entire interior, so an equality involving one eigenvalue need not imply flatness. We establish the exact three-dimensional two-sided range and demonstrate equality on nonflat smooth balls. In addition, controlling the variation of the normalized eigenvalues across degrees yields sharp lower ratios in every dimension, and reveals an optimal one-drop radial profile for adjacent high-degree ratios in the relaxed class.
\begin{theorem}\label{th:3}
For $n=3$, $p=m(m+1)$ and $m\ge1$, the exact infimum and supremum of $F_m$ are
\[
 L_m=2p\sqrt p\,
 \frac{m+\sqrt p\tanh(\sqrt p/(2m+3))}
      {\sqrt p+m\tanh(\sqrt p/(2m+3))},\qquad 2p^{3/2}.
\]
Neither endpoint is attained. At each fixed $0<c<1$, nonflat smooth balls exist with $F_m<E_m$, $F_m=E_m$ and $F_m>E_m$. Either strict sign can be realized simultaneously on any prescribed finite list of modes. The best constants independent of $m$ in the comparison of $F_m$ with $E_m$ are $L_1/5$ and $4\sqrt2/5$.
\end{theorem}
\begin{theorem}\label{th:ratio}
Let $l>m\ge1$. If $k\ge1$, put $A_j=\sqrt{p_j+k^2c^2/4}-kc/2$ and $U_j=A_j^2(2A_j+nc)$. Then
\[
 \left(\frac{p_l}{p_m}\right)^{3/2}\le\frac{U_l}{U_m}
 \le\frac{F_l}{F_m}
 \le\left(\frac lm\right)^2\frac{2l+k+2c}{2m+k+2c}.
\]
The middle lower bound is sharp at fixed slope, and the first over all strictly convex boundaries. The high-degree adjacent ratio is treated in Theorem~\ref{th:highfreq}. In dimension two both ends below are sharp at fixed $c$:
\[
 \left(\frac lm\right)^2\frac{l+1}{m+1}\le\frac{F_l}{F_m}
 \le\left(\frac lm\right)^2\frac{l+c}{m+c}.
\]
\end{theorem}

Section~\ref{sec:states} derives the radial state system and its compactification. Proposition~\ref{prop:reach} in Section~\ref{sec:reach} describes the single-mode reachable set, from which we obtain the sharp three-dimensional endpoints and the alternative fourth-order output. Section~\ref{sec:ratios} compares different degrees by differentiating the state system. Section~\ref{sec:highfreq} identifies the leading variational kernel and unique optimal relaxed drop for the high-frequency problem. Section~\ref{sec:enclose} provides a convergent two-sided finite-degree enclosure over all admissible monotone profiles.

\section{Radial states and their compactification}\label{sec:states}
Set $t=-\int_r^R ds/h(s)$ and $a(t)=h'(r)$. Since the radial Ricci curvature is $-(n-1)h''/h$, $a$ decreases from $1$ to $c\in(0,1]$. Conversely, take a smooth nonincreasing $a:(-\infty,0]\to[c,1]$ with $a(0)=c$ and $a=1$ on $(-\infty,-T_0]$ for some $T_0>0$. Setting $h(t)=H\exp(-\int_t^0 a(s)\,ds)$ and $r(t)=\int_{-\infty}^t h(s)\,ds$ gives a smooth pole, $h''=\dot a/h\le0$, tangential Ricci $-h''/h+k(1-a^2)/h^2\ge0$ and strictly convex boundary of principal curvature $c/H$.
Let $u$ be the regular harmonic mode of degree $m$ and write $p=p_m$. Its radial operator is
\[
 L_m u=h^{1-n}(h^{n-1}u')'-p h^{-2}u.
\]
The regular indicial exponent is $m$ (the other is $-m-k$). Choose the coefficient of $r^m$ positive; $u,u'>0$ follows from $(h^{n-1}u')'=p h^{n-3}u$. To obtain a biharmonic mode solve $L_mw=u$ and adjust the harmonic summand for $w'(R)=0$, or $w(R)=0$ for the alternative condition $\Delta w=\eta\partial_\nu w$. Green's identity gives
\[
 I=\int_0^R h(r)^{n-1}u(r)^2\,dr=H^{n-1}(u w'-w u')(R).
\]
Consequently $\xi=H^{n-1}u'(R)^2/I$ and $\eta=H^{n-1}u(R)^2/I$. The ordinary Steklov output is $\sigma=u'(R)/u(R)$. Spherical harmonic projection exhausts the solutions; the homogeneous Dirichlet or Neumann harmonic mode is zero for $m>0$. The constant angular mode has $\xi=\sigma=0$. Evaluate the same quotients at the moving endpoint and set
\[
 z=\dot u/u=h\sigma,\qquad B=h\eta=\frac{h^nu^2}{\int_{-\infty}^t h(s)^nu(s)^2\,ds},\qquad F=z^2B.
\]
In conformal time $L_m u=0$ becomes $\ddot u+ka\dot u=pu$, since $d/dr=h^{-1}d/dt$, and $(h^nu^2)^{\cdot}=(na+2z)h^nu^2$. Differentiating the states gives
\begin{align}
 \dot z&=p-z^2-kaz,& \dot B&=B(na+2z-B),\label{eq:zb}\\
 \dot F&=B(2pz+(2-k)az^2-F).\label{eq:F}
\end{align}
The flat data are $(m,2m+n,E_m)$. At constant slope $a$ the limiting states are $A_m(a),\,2A_m(a)+na,\,U_m(a)$, given by the same formulas as in Theorem~\ref{th:ratio} with $c=a$. The moving positive equilibrium of the first equation is nondecreasing, so
\[
 m\le z\le A_m(a)\le\sqrt p,\qquad 2m+nc\le B\le2m+n.
\]
For the last bound use $na+2A_m(a)=2a+\sqrt{4p+k^2a^2}\le2m+n$. Both $z_m$ and $B_m$ increase strictly with real $m>0$, by scalar comparison for $z$ and the formula $B_m(0)^{-1}=\int_{-\infty}^0\exp(-\int_t^0(na(s)+2z_m(s))\,ds)\,dt$. The strict increase of $z_m$ makes this integral strictly decrease. The ordering by degree is thus the ordering of distinct positive $\xi$.

Allow all measurable nonincreasing $a$ between $c$ and $1$, identifying changes on null sets. First truncate the past and start with flat data at $-T$. The difference of two $z$ states for a common control decays at least as $e^{-2mT}$; $J=B^{-1}$ satisfies $\dot J=1-(na+2z)J$, so its dependence on initial data is bounded by $C(1+T)e^{-2mT}$. Variation of constants gives continuity with respect to local $L^1$ convergence of controls. Truncation, monotone step approximation and convolution with a positive smooth kernel, leaving short constant end segments, realize every relaxed endpoint as a smooth limit, at the same $H,c$. For $c=0$ let positive terminal slopes tend to zero. Conversely bounded monotone controls have locally $L^1$-convergent subsequences by Helly selection. These statements also hold simultaneously for finitely many modes.
\section{An exact reachable set}\label{sec:reach}
Suppose $k\ge1$ and $0\le c<1$. Drop from the flat state to the constant slope $c$ and write $f_c(z_c(s))=F_c(s)$; $z_c$ strictly increases to $A=A_m(c)$. Set
\[
 D(z)=\frac{(k+2)pz+(k-2)z^3}{k},\qquad \beta=(k-2)/k.
\]
\begin{proposition}\label{prop:reach}
The closed set of single-mode pairs is exactly
\[
 m\le z\le A,\qquad f_c(z)\le F\le D(z).
\]
For $0<c<1$ the smooth range is its strict interior. The two other data are then determined by $z=H\sigma$ and $H\eta=F/z^2$.
\end{proposition}
\begin{proof}
Eliminate $a$ from \eqref{eq:zb}--\eqref{eq:F}. With $W=Fz^{-\beta}$ and $P=D z^{-\beta}$, use $\dot W=z^{-\beta}(\dot F-\beta F\dot z/z)$ and $F=z^2B$. The coefficient of $az^2$ in the bracket is $2-k+\beta k=0$, leaving $\dot W=B(P-W)$. The derivative of $P$ has the sign of $2(k+2)p+2(k+1)(k-2)z^2$, positive even for $k=1$ since $z^2\le p$. Thus $W\le P$; the deficit is the integral of $P'(z)\dot z$ with positive kernel $\exp(-\int_t^0 B)$. For $W_c=z^{-\beta}f_c(z)$ one has
\[
 W_c'(p-z^2-kcz)=z^{\beta-2}W_c(P-W_c),\qquad W_c'\ge0.
\]
Since $\dot z\le p-z^2-kcz$, $W_c(z(t))$ is a subsolution of the scalar $W$ equation. Smooth nonflat profiles make both inequalities strict after a slope transition: the upper deficit has positive integrand somewhere, and the lower subsolution inequality is strict on an interval with $c<a<1$ and $z>m$.

Fix $m<z_0<A$ and set $b_0=(p-z_0^2)/(kz_0)$. Drop first to $b\in[c,b_0)$ until time
\[
 T(b)=\int_m^{z_0}\frac{dz}{p-z^2-kbz},
\]
then drop to $c$ at the endpoint. The first choice $b=c$ gives the lower edge; $b\uparrow b_0$ gives $T\to\infty$ and the equilibrium value $D(z_0)$. Continuity fills the interval. For a strict interior target choose two interior $b$ bracketing it. Smooth both jumps over short intervals; the constant-portion length can still be adjusted continuously to give exactly $z_0$, since its speed at the target stays uniformly positive and the last short flow has positive derivative in the initial state. The two endpoint $F$ values still bracket the target. The intermediate value theorem finishes the smooth realization. The collapsed extreme $z$ endpoints follow by limits.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:3} and fixed-slope extrema]
$D$ is increasing up to $A$ (in dimension three $D'=3(p-z^2)$). Hence $\sup F=U_m(c)>E_m$ for $c<1$. For $k\ge2$, $\beta\ge0$ and $W,z$ increase, giving $\inf F=E_m$. For $k=1$ put $\Phi_c(s)=2p z_c(s)+c z_c(s)^2$. It increases strictly and $\dot F_c=B_c(\Phi_c-F_c)$, with $F_c(0)-\Phi_c(0)=(1-c)m^2>0$. The difference multiplied by $\exp(\int B_c)$ has strictly negative derivative, and must cross zero since the eventual limit $U_m(c)$ exceeds $E_m$. The unique crossing gives the exact fixed-slope minimum. Short or long constant segments, then smoothing, give both strict signs for any finite set of degrees; continuous variation at fixed $c$ gives equality without flatness.

Allowing $c\downarrow0$ gives the extreme range because slope zero gives the fastest trajectory. On its constant segment, $\ddot u=pu$, $u(0)=1$, $\dot u(0)=m$ and $F_0=\dot u^2/I_s$ with $I_s=(2m+3)^{-1}+\int_0^s u^2$. The minimum solves $u\dot u-2pI_s=0$. This difference starts at $m-2p/(2m+3)=m/(2m+3)$. Its derivative is $\dot u^2-pu^2$, constant along $\ddot u=pu$ since its derivative is $2\dot u(\ddot u-pu)=0$, and hence equals $m^2-p=-m$. Its unique zero is $s=(2m+3)^{-1}$. Substitution in the hyperbolic-sine solution gives $L_m$. Positive terminal slopes give strictly interior values; both limiting values are approximated by the compactification.

The upper ratio $2p^{3/2}/E_m$ decreases with $m$ by logarithmic differentiation. For the lower ratio put $x=(2m+3)^{-1}$, $s=x\sqrt p<1/2$, $K=\tanh(s)/s$. Then
\[
 1-L_m/E_m=x\,\frac{2-(1+x)K}{2+(1-3x)K}.
\]
Integration of $1-\tanh^2s$ gives $1-s^2/3\le K\le1$. The deficit is at least $1/15$ for $m=1$. For $m\ge2$, use $x\le1/7,\, K\ge11/12$ to bound it by $x(13-11x)/(35-33x)<1/15$. This proves the uniform statement.
\end{proof}
\subsection{The alternative fourth-order output}
For the other fourth-order output $B$, the joint range shows its minimum also lies on the fast curve. There it is the unique crossing $B_c=nc+2z_c$: the integrating factor $\exp(\int B_c)$ times their difference has derivative $-2\dot z_c\exp(\int B_c)$. If $\lambda=2A+kc$, then $\dot z_c\asymp e^{-\lambda s}$ by separation of the Riccati equation, while $B_c-(\lambda+2c)$ is integrable by exponential convergence. The integral of that negative derivative diverges even for $c=0$. The maximum of $B$ is $2m+n$; for degree zero the range is $[nc,n]$ in the closure. In two dimensions $z=m$ and the sharp bounds are $2m+2c\le B\le2m+2$.
\section{Comparing two different degrees}\label{sec:ratios}
\begin{proof}[Proof of Theorem~\ref{th:ratio}]
For $k\ge1$ set $\alpha=\sqrt p$, $x=z^2/p$, $e=\partial_{\log\alpha}\log z-1$, $Z=p/(zB)$ and $L=\partial_{\log\alpha}\log F$. Using $\partial_{\log\alpha}p=2p$, differentiation of the two state equations gives
\begin{align*}
 \dot e&=(p/z+z)\{(1-x)/(1+x)-e\},\\
 \dot Z&=p/z-(p/z+z+2a)Z,\\
 \dot L&=B\{2[1+Z+(1-Z)e]-L\}.
\end{align*}
These operations may first be made at finite starting time. On a compact interval of positive degrees the damping factors are uniformly positive; the bounded solutions of the linear differentiated equations converge locally uniformly as the starting time tends to $-\infty$, so the derivative formulas persist.

As $x$ increases in time, the first line gives $(1-x)/(1+x)\le e\le k/(2m+k)$. The joint upper bound $F\le D$ and the second line give
\begin{equation}\label{eq:Zrange}
 Z_*(x):=\frac{k}{k+2+(k-2)x}\le Z\le\frac{m+k}{2m+k+2c}<1.
\end{equation}
The upper endpoint in \eqref{eq:Zrange} is strictly less than one because $m+k<2m+k+2c$. The instantaneous target for $Z$ is $p/(p+z^2+2az)$ and $z\ge m$, $a\ge c$. The target for $L$ increases separately with $e,Z$; it is at least $L_*(x)=4(1+xZ_*(x))/(1+x)$. This decreases on $(0,1]$: $Z_*$ is nonincreasing and less than one when $k\ge2$; for $k=1$ one has $L_*=12/((3-x)(1+x))$. Hence the lower target decreases along the trajectory, and
\[
 \partial_{\log\alpha}\log U_m(c)=L_*(A_m(c)^2/p)\le L,\qquad
 L\le 2\left[1+\frac{k}{2m+k}+
  \frac{2m}{2m+k}\frac{m+k}{2m+k+2c}\right].
\]
The constant-slope derivative on the left is at least $L_*(1)=3$. Multiply by $\partial_m\log\alpha=(2m+k)/(2p)$ and integrate: the upper integrand simplifies to $2/m+2/(2m+k+2c)$. This proves the first comparison. Long final constant segments tend to the joint equilibria (in both modes for the same profile), and then $c\downarrow0$ gives the uniform sharp lower bound. Applying the same integration to $1+e$ gives $A_l/A_m\le z_l/z_m\le l/m$, both sharp. In particular $z^\gamma B$ also has the equilibrium sharp lower ratio for $\gamma\ge2$.

When $k=0$, $z_m=m$ and $J_m=1/B_m$ is the integral on $s\ge0$ of $\exp(-2ms-2\int_0^s a(-v)\,dv)$. The ratio $J_l/J_m$ is the expectation of $e^{-2(l-m)s}$ under this normalized density. Its density divided by the slope-one density increases, and divided by the slope-$c$ density decreases. Chebyshev's association inequality, obtained by integrating $(f(s)-f(t))(g(s)-g(t))$ against the product measure, gives the corresponding order of expectations and the asserted bounds. Constant-slope limits attain both. For $k>0$ the Euclidean ratio itself is neither an upper nor a lower bound: after a sudden drop to $c<1$, the first derivative of $\log F_m$ is $(k-2)(1-c)$ and its second is $(1-c)\{n(2m+n)-2k(m+k)\}$. The second derivative of the log ratio at the drop is therefore $4(l-m)(1-c)>0$. A short final segment gives $F_l/F_m>E_l/E_m$, a long one gives $F_l/F_m<E_l/E_m$ since $L_*(A_m(c)^2/p)<L_*(m^2/p)$. Smoothing preserves each strict inequality.
\end{proof}
\section{The sharp high-frequency control}\label{sec:highfreq}
For $k\ge1$, let $0\le\gamma\le2$, $V_m=z_m^\gamma B_m$ and $V_m^0=m^\gamma(2m+n)$. Thus $\gamma=2$ and $\gamma=0$ include both fourth-order conditions. Push the nonnegative slope-loss measure forward by $s=-2mt$ to $[0,\infty]$; write $\mu$ for the result, of mass $q=1-c$. Atoms at either endpoint are allowed in the closure. Set $d=(\gamma k-2)/2$ and
\[
 G(s)=-d+[d(1+s)+ks^2/2]e^{-s},\qquad s_* =2-\gamma+2/k.
\]
\begin{theorem}\label{th:highfreq}
Uniformly over profiles,
\[
 m^2\log\frac{V_{m+1}/V_m}{V_{m+1}^0/V_m^0}
   =\int G\,d\mu+O_{k,\gamma}(q/m).
\]
At every sufficiently large fixed $m$ and $q>0$ the unique maximizing relaxed profile has $\mu=q\delta_{x_m}$, $x_m=s_*+O_{k,\gamma}(1/m)$. In particular the normalized supremum for $\xi$ is
\[
 1+\frac{1-c}{m^2}\bigl[(k+1)e^{-2/k}-(k-1)\bigr]+O_k((1-c)m^{-3}).
\]
\end{theorem}
\begin{proof}
Let $\varepsilon=1/m$, $v=2mt$, $Q(v)=\mu([-v,\infty])$, and consider degree $l=\lambda m$ near $m$. Write $u=z_l-l$, $w=B_l-(2l+n)$. Then
\begin{align*}
 u'+\lambda u&=\tfrac{k\lambda}{2}Q-\tfrac\varepsilon2[k(1-Q)u+u^2],\\
 w'+\lambda w&=\lambda(-nQ+2u)+\tfrac\varepsilon2(n+w)(-nQ+2u-w).
\end{align*}
With $Kf(v)=\int_0^\infty\lambda e^{-\lambda r}f(v-r)\,dr$, the solution at $\varepsilon=0$ is $u_0=kKQ/2$, $w_0=-nKQ+kK^2Q$. Solving the first linear equation before the second gives a fixed point $X=X_0+\varepsilon\mathcal T(X)$ on $L^\infty$, where $\mathcal T$ uses bounded convolutions and quadratic products only. For $\lambda\in[3/4,5/4]$ all fixed-order parameter derivatives of the convolution are bounded by exponential moments. On a fixed large ball for $\|Q\|_\infty\le2$, small $\varepsilon$ makes the map invariant and its Lipschitz constant at most $1/2$. Differentiation of the equation and the bound $\|(I-\varepsilon D\mathcal T)^{-1}\|\le2$ give uniform mixed derivatives, including Fr\'echet derivatives in $Q$. Since $\|Q\|_\infty\le q$ and the solution vanishes when $Q=0$, integrating the uniform Fr\'echet derivative bounds along the segment $\rho Q$, $0\le\rho\le1$, gives the factor $q$ for remainders that vanish at $Q=0$. The same argument applies to their required $\lambda$ derivatives.

The normalized single-mode logarithm is
\[
 \mathcal W=\gamma\log(1+\varepsilon u(0)/\lambda)+
 \log(1+\varepsilon w(0)/(2\lambda+n\varepsilon)).
\]
For a step with jump at $-s$ the two convolution outputs are $1-e^{-\lambda s}$ and $1-(1+\lambda s)e^{-\lambda s}$. Integrating these and Taylor expanding yields
\[
 \mathcal W=\varepsilon\lambda^{-1}\int f(\lambda s)\,d\mu(s)+O(\varepsilon^2 q),
 \qquad f(x)=d(1-e^{-x})-\tfrac{k}{2}xe^{-x}.
\]
The error has the same bound after one $\lambda$ derivative by the fixed point estimates. Subtract $\lambda=1$ from $\lambda=1+\varepsilon$, divide by $\varepsilon^2$, and use $\left.\frac{d}{d\lambda}(\lambda^{-1}f(\lambda s))\right|_{\lambda=1}=sf'(s)-f(s)=G(s)$. The unique maximum is $s_*$ since $G'=s(1+(2-\gamma)k/2-ks/2)e^{-s}$. Choosing $q\delta_{s_*}$ proves sharpness at first order. Conversely the normalized measures of near optimizers converge to this mass if their normalized coefficient tends to its maximum, by compactness and strictness of the maximum.

For the exact shape, denote the scaled difference by $\mathcal J(Q)$ and write $P_Q(x)=D \mathcal J(Q)[\mathbf1_{[-x,0]}]$. Differentiating the expansion first in $Q$, then in $\lambda$, gives $\|P_Q-G\|_\infty=O(\varepsilon)$. On compact interior intervals the bound also holds in $W^{2,\infty}$. To verify uniformity at jump discontinuities of $Q$, write the two-state equation $X'=\Phi(X,Q)$ and let $U$ be the fundamental matrix of $\Phi_X$. For either individual logarithm,
\[
 D \mathcal W[\mathbf1_{[-x,0]}]=\mathcal W_X\int_{-x}^0 U(0,v)\Phi_Q(X(v))\,dv.
\]
The limiting constant matrix has diagonal $-\lambda$, a single lower off-diagonal $2\lambda$, and hence uniform exponential decay. The $O(\varepsilon)$ bounded perturbation preserves a smaller decay rate by variation of constants. The states, $U(0,v)$, and their fixed-order parameter derivatives have locally uniformly bounded first time derivatives by their differential equations. Since $\Phi$ is affine in $Q$, $\Phi_Q(X(v))$ has this regularity as well, without differentiating $Q$. The integral and its parameter derivatives therefore have two bounded $x$ derivatives. Factoring $\varepsilon$ out of $\mathcal W_X$ and Taylor expanding the $\lambda$ difference gives the same $O(\varepsilon)$ error in this norm, with leading term already identified pointwise. Exponential decay permits Fubini for signed superpositions of steps, including $x=\infty$.

In a fixed small neighborhood of $s_*$ the second derivative of $G$ is strictly negative. The preceding two estimates put every global maximum of $P_Q$ in that neighborhood and give strict concavity there, uniformly in $Q$. If $\mu$ maximizes in the compact class, vary toward $q\delta_x$: the one-sided derivative gives $qP_Q(x)\le\int P_Q\,d\mu$. Thus $\mu$ is supported at the unique maximum of $P_Q$, within $O(\varepsilon)$ of $s_*$. To exclude two different maximizing single drops, restrict to $Q=q\mathbf1_{[-x,0]}$. The endpoint is the smooth constant-control flow for duration $x$. Its finite-time derivatives in $x,\lambda,\varepsilon,q$ are uniformly bounded, and the remainder vanishes at $q=0$. Hence $\mathcal J(q\mathbf1_{[-x,0]})/q=G(x)+O(\varepsilon)$ in $C^2$ on that neighborhood. Strict concavity gives uniqueness. Smooth warped balls approximate this optimal limiting drop in the relaxed closure. At finite degrees, the scheme of Section~\ref{sec:enclose} gives enclosures without prescribing the profile shape.
\end{proof}
\section{Finite enclosure}\label{sec:enclose}
At finite degrees, monotone tube comparison yields rigorous two-sided enclosures over all nonincreasing controls. On a time cell with $\ell\le a(t)\le b$, solve constant-coefficient comparison systems with slope pairs $(a_1,a_2)=(b,\ell)$ for the lower bound and $(\ell,b)$ for the upper bound, using $a_1$ in the equation for $z$ and $a_2$ in the density term of the equation for $B$. The scalar comparison principle applies first to $z$, then to $B$, using their positivity. To evaluate each constant-coefficient system rigorously, take $\kappa_m=m+k$, $v=\dot u/\kappa_m$, where $\ddot u=pu-ka_1\dot u$, and $Y=u^2/B$. Since $(1/B)^{\cdot}=1-(na_2+2\dot u/u)/B$, one has $\dot Y=u^2-na_2 Y$. Then $X=(u^2,uv,v^2,Y)^t$ satisfies $\dot X=MX$ with
\[
 M=\begin{pmatrix}0&2\kappa_m&0&0\\p/\kappa_m&-ka_1&\kappa_m&0\\0&2p/\kappa_m&-2ka_1&0\\1&0&0&-na_2\end{pmatrix}.
\]
Adding $\rho I$ with $\rho=\max(2ka_1,na_2)$ multiplies every component by the same positive scalar and gives a nonnegative matrix, recovering $z=\kappa_m X_2/X_1$ and $B=X_1/X_4$. At duration $s$, its scaled row norm is at most $C=s(\rho+2\kappa_m)$. The Taylor tail after term $w_j$ is bounded coordinatewise by $\|w_j\|_\infty C/[(j+1)(1-C/(j+2))]$ once $j+2>C$. This gives rational outward enclosures for $\kappa_m X_2/X_1$ and $X_1/X_4$ from positive initial data. For $n=3,H=1$, drop smoothly from $1$ to $1/2$ within $1/1000$ units of conformal time. The interval evaluation across the entire transition and a final constant piece gives the following enclosures, compared with $E_1=5$ and $E_2/E_1=28/5$:
\[
\begin{array}{c|cc}
s &F_1&F_2/F_1\\\hline
1/4&(4.85,4.87)&(5.66,5.69)\\
1&(5.29,5.30)&(5.45,5.46)
\end{array}
\]
so both sides of $5$ and of $28/5$ occur on actual smooth examples.

To cover all profiles, partition $[-T,0]$ into cells of width $\delta$ and slope into bins of width $\eta$. Enumerate nonincreasing bin labels, using the left upper and right lower edges for each tube; use the same labels for both degrees. Each box also gives a realizable right-edge step profile, bounding the extremum from the opposite side. Telescoping the bin gaps bounds the integrated width by $(1-c)\delta+T\eta$. The damped equations for $z$ and $1/B$ give endpoint width at most $C_{n,m,l}((1+T)e^{-2mT}+(1-c)\delta+T\eta)$ plus outward arithmetic error. Thus first converging the arithmetic and the mesh at fixed $T$, then taking $T\to\infty$, gives both extrema. The computational bottleneck is the combinatorial growth of monotone label paths as the mesh is refined.
\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}